\documentclass[11pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Linear rank inequalities are undecidable over all fields simultaneously},
  pdfauthor={Dakota Charles Baker},
  pdfsubject={Version 2.1, December 29, 2026}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\len}{\operatorname{len}}
\newcommand{\id}{\mathbf{1}}
\newcommand{\gr}{\operatorname{gr}}
\newcommand{\hA}{\widehat A}

\title[Linear rank inequalities are undecidable]{Linear rank inequalities are undecidable\\ over all fields simultaneously}
\author{Dakota Charles Baker}

\begin{document}

\begin{abstract}
A linear rank inequality is a linear inequality between dimensions of sums of subspaces $X_1,\dots,X_n$ of a finite-dimensional vector space.  We prove that the problem of deciding validity of linear rank inequalities, with the number $n$ of subspaces part of the input, is undecidable over every fixed field $k$, and that the problem of deciding validity simultaneously over all fields is also undecidable.  The fixed-field undecidability of linear rank inequalities was also proved three days before Version~1 by EW (doi:10.5281/zenodo.25144641, December~13, 2026), and both the fixed-field and simultaneous-over-all-fields undecidability statements for linear rank inequalities are contained in a stronger result of R.~Chen (arXiv:2612.24918, December~15, 2026), obtained independently and concurrently by different methods.  We obtain both statements from an intermediate result: for inequalities between dimensions of lattice terms (built with sums and intersections) in five subspaces, the same two statements hold.  The proof encodes the halting problem for two-counter machines by a robust rank gap for matrix equations, compiles matrix ranks into dimensions of lattice terms in five subspaces with an explicit error-correction lemma that turns an approximate frame into an exact one, and eliminates intersections by auxiliary variables and penalties.  A third result is a version over the $p$-adic integers: for a fixed prime $p$, a universal sign problem for lengths of subgroups of a quotient of exponent dividing $p^9$ of a triple of lattices is undecidable.
\end{abstract}

\maketitle

\begin{center}
\small Version 2.1, December 29, 2026
\end{center}

\section{Introduction}

\subsection{The problems}
Let $k$ be a field.  A \emph{lattice term} in variables $x_1,\dots,x_m$ is an expression built from the variables by the binary operations $+$ and $\cap$.  For subspaces $X_1,\dots,X_m$ of a finite-dimensional $k$-space $V$ a term $t$ has a value $t(X)\le V$.  The problem $\mathrm{DIM}_k(m)$ is: given lattice terms $t_1,\dots,t_r$ in $m$ variables and integers $b_1,\dots,b_r$, decide whether
\begin{equation}\label{eq:dim}
\sum_{j=1}^rb_j\dim t_j(X_1,\dots,X_m)\ \ge\ 0
\end{equation}
for every finite-dimensional $k$-space $V$ and all subspaces $X_1,\dots,X_m\le V$.

If only $+$ is allowed, \eqref{eq:dim} is a \emph{linear rank inequality} (the term is used as in \cite[\S1, p.~1]{DFZ}; see Hammer--Romashchenko--Shen--Vereshchagin \cite[\S3, p.~451]{HRSV} for inequalities of this kind): a combination $\sum_{S\subseteq[n]}c_S\dim(\sum_{i\in S}X_i)\ge0$.  The problem $\mathrm{RANK}_k$ is: given $n$ (part of the input) and the integers $c_S$ (as a list of the nonzero ones), decide whether this holds for all finite-dimensional spaces and all subspaces $X_1,\dots,X_n$.  The variants asking for validity \emph{simultaneously over all fields}, that is, over every field $k$ at once, are denoted $\mathrm{DIM}_{\mathrm{all}}(m)$ and $\mathrm{RANK}_{\mathrm{all}}$.

\subsection{Results}
Two-counter machines are defined in Section~\ref{sec:machine}.

\begin{theorem}\label{thm:five}
There is an algorithm that, given a deterministic two-counter machine $\mathfrak M$, produces lattice terms $t_1,\dots,t_r$ in five variables and integers $b_1,\dots,b_r$ such that
\begin{itemize}
\item if $\mathfrak M$ does not halt, inequality \eqref{eq:dim} holds over every field;
\item if $\mathfrak M$ halts, inequality \eqref{eq:dim} fails over every field.
\end{itemize}
Consequently $\mathrm{DIM}_k(5)$ is undecidable for every field $k$; so is the problem $\mathrm{DIM}_{\mathrm{all}}(5)$ of deciding validity simultaneously over all fields.
\end{theorem}

\begin{theorem}\label{thm:join}
There is an algorithm that, given a deterministic two-counter machine $\mathfrak M$, produces an integer $n$ and integers $c_S$ ($S\subseteq[n]$) such that the linear rank inequality $\sum_Sc_S\dim\sum_{i\in S}X_i\ge0$ holds over every field if $\mathfrak M$ does not halt and fails over every field if $\mathfrak M$ halts.  Consequently $\mathrm{RANK}_k$ is undecidable for every field $k$, and the problem $\mathrm{RANK}_{\mathrm{all}}$ of deciding validity simultaneously over all fields is undecidable.
\end{theorem}

The number of variables $n=5+(\text{number of intersections in the terms})$ grows with the machine.  Theorem~\ref{thm:join} says nothing about a fixed number of variables.  For a sufficiently large fixed number of subspaces, undecidability is stated by Chen~\cite[Corollary~7]{Chen1}; see Section~1.3.

\medskip
For the third result let $R=\Z_p$, and call $(E;L_1,L_2,L_3)$ a \emph{triple} if $E$ is a free $R$-module of finite rank, $L_i\le E$ are submodules with $E/L_i$ torsion-free, and $\Lambda=L_1\oplus L_2\oplus L_3$ is a direct sum of finite index in $E$.  Let $\bar L_i=L_i\otimes\Q_p$, $Q=E/\Lambda$ (a finite abelian $p$-group) and $\alpha=((E\cap(\bar L_1+\bar L_2))+\Lambda)/\Lambda\le Q$.  A \emph{shift term} is an expression built from the constants $q$ and $a$ by $+$, $\cap$, $X\mapsto pX$ and $X\mapsto(X:p)=\{x:px\in X\}$.  Its value in a triple is a subgroup of $Q$, with $q\mapsto Q$ and $a\mapsto\alpha$.  The \emph{length} $\len(H)$ of a finite abelian $p$-group $H$ is $\log_p|H|$.

\begin{theorem}\label{thm:padic}
Fix a prime $p$.  The following problem is undecidable: given shift terms $\tau_1,\dots,\tau_r$ and integers $b_j$, decide whether $\sum_jb_j\len\tau_j\ge0$ for every triple with $p^9Q=0$.
\end{theorem}

\subsection{Related work}
For $n=5$ variables Dougherty, Freiling and Zeger~\cite[\S2, pp.~2--3, and \S4, pp.~16--19]{DFZ} determined all linear rank inequalities, by $24$ inequalities in addition to Shannon's and Ingleton's; their list, with its permuted forms, is complete over every field.
Since the list is finite, validity of join-only inequalities in $n\le5$ variables, over any fixed field or over all fields, is decidable.  Indeed an inequality in fewer than five variables is valid exactly when it is valid as an inequality in five variables, and a five-variable inequality, with the vanishing term for $S=\emptyset$ dropped, is valid if and only if it is a nonnegative rational combination of the listed inequalities and their permuted forms, which is the feasibility of a linear program with rational data.  Hence no algorithm as in Theorem~\ref{thm:five} can produce join-only terms for every machine, and no algorithm as in Theorem~\ref{thm:join} can keep $n\le5$ for every machine: Theorem~\ref{thm:join} needs at least six variables for some machines.  These consequences, and the decidability for $n\le5$, are our inference from the completeness of the list; Dougherty, Freiling and Zeger state neither.  We do not address fixed $n\ge6$.  In 2020 Abo Khamis, Kolaitis, Ngo and Suciu~\cite[\S1, p.~2]{AKNS} recorded as open the decidability of linear information inequalities, that is, of linear inequalities valid for entropic vectors; a recent preprint of Chen~\cite[Theorem~2]{Chen1} states that the validity of such an inequality is co-r.e.-complete, and that this remains true for some fixed number of random variables.  Yashfe~\cite[Theorem~1]{Yashfe} proves that a different problem, membership of an integer vector in the closure of the entropic cone, is undecidable.  The problem treated here, validity over linear rank functions, is not the problem of validity over entropic vectors: linear rank functions are, up to a positive factor, entropic \cite[\S1, p.~1]{DFZ} (see also \cite[Theorem~2, p.~451]{HRSV}), and Ingleton's inequality separates the two classes \cite[Theorem~4, p.~456]{HRSV}.  For linear images of the cones spanned by linear rank functions see Chen~\cite[Theorems~1 and~4]{Chen2}; Sun~\cite[Theorem~1]{Sun} states that these cones are not polyhedral for $n\ge20$ subspaces, over any nonempty collection of fields.  Undecidability results of K\"uhne and Yashfe~\cite[Theorem~1.3]{KY1}, \cite[Theorems~1.2 and~1.4]{KY2} concern representability of matroids, and those of Li~\cite[Corollary~5]{Li1}, \cite[Theorem~3 and Corollary~4]{Li2} concern conditional and affine information inequalities and conditional independence implication; Hatami and Norine~\cite[Theorem~2.12]{HN} prove undecidability of linear inequalities between graph homomorphism densities by a robust encoding.
These theorem numbers are those of the arXiv versions.  For unsolvability of the word problem of free modular lattices, that is, for identities in modular lattices, see Freese~\cite[Theorem~2.6]{Freese} (five generators) and Herrmann~\cite[Theorem~1]{Herrmann} (four generators); for identities in finite modular lattices see~\cite[Theorem~1.2]{HerrmannFinite}.  Hutchinson~\cite{Hutchinson} and Lipshitz~\cite{Lipshitz} showed (see \cite[\S1]{HerrmannFinite}) that there is a finitely presented modular lattice with unsolvable word problem.
The word problem of a presentation asks about implications between lattice equations.  For subspaces of vector spaces over a given field, identities are decidable (Herrmann and Huhn; see \cite[\S1]{HerrmannFinite}), whereas implications are not: this holds already for finite-dimensional spaces over a fixed finite field, with five generators \cite[Corollary~9.1 and the remark following it]{HerrmannFinite}.  Theorem~\ref{thm:five}, by contrast, concerns a single inequality between dimensions, with no hypotheses.
Prior to Version~1 (16~December 2026), a preprint and Lean~4 formalization by EW~\cite{EW26} (13~December 2026) encoded two-counter machine halting into an unconditional homogeneous linear information inequality, establishing undecidability of unconditional linear information inequalities and of fixed-field linear rank inequalities.  Chen~\cite[Corollary~7]{Chen1} states that over every fixed field the validity of homogeneous integer linear rank inequalities is co-r.e.-complete, even for a sufficiently large fixed number of subspaces, and that the same holds for validity simultaneously over all fields.  Chen's preprint was submitted to arXiv on 15~December 2026; Version~1 of the present paper (doi:10.5281/zenodo.25309749) is dated 16~December 2026, and the two works were obtained independently.  The undecidability of $\mathrm{RANK}_k$ and $\mathrm{RANK}_{\mathrm{all}}$ asserted in Theorem~\ref{thm:join} is contained in that corollary, which is stronger.  The proofs are different: Chen encodes two-stack machines by entropy inequalities and transfers the argument to ranks, while here two-counter machines are encoded by a rank gap for matrix equations, which is compiled into five subspaces, after which intersections are eliminated.  Corollary~7 does not concern lattice terms in five subspaces, but the undecidability statements of Theorems~\ref{thm:five} and~\ref{thm:padic} follow from it by a substitution, given in Remark~\ref{rem:chen}, that does not use Lemmas~\ref{lem:gap} and~\ref{lem:correct}.  The first assertions of Theorems~\ref{thm:five} and~\ref{thm:join}, a single computable map whose instances are valid over every field or fail over every field, are not part of the statement of Corollary~7.  We are not aware of a statement of Theorem~\ref{thm:five} in the literature; we make no priority claim.

\subsection{Organization}
Section~\ref{sec:prelim} collects facts on the distance between subspaces.  Section~\ref{sec:machine} proves a robust rank-gap lemma for counter machines.  Section~\ref{sec:frame} compiles it into five subspaces and proves Theorem~\ref{thm:five}.  Section~\ref{sec:meet} proves Theorem~\ref{thm:join}, and Section~\ref{sec:padic} Theorem~\ref{thm:padic}.

\subsection*{Version 2}
This version gives exact references for the results cited, writes out the reduction to machines started with both registers $0$ and the linear-programming argument above, corrects an aside in the introduction on the number of variables, and makes small corrections of notation and wording in the proofs.  It also adds references to recent work of Chen, Sun and Yashfe, among them Chen's Corollary~7, which contains the undecidability statements of Theorem~\ref{thm:join}, and Remark~\ref{rem:chen}, which derives from that corollary the undecidability statements of Theorems~\ref{thm:five} and~\ref{thm:padic}.  The statement in Version~1 that we were not aware of a statement of Theorem~\ref{thm:join} in the literature is withdrawn.  No theorem has changed.

\subsection*{Version 2.1}
Version~2.1 (December~29, 2026; succeeding Version~2, doi:10.5281/zenodo.25553761) adds a citation in the abstract and Section~1.3 to the prior December~13, 2026 Zenodo preprint of EW~\cite{EW26} (doi:10.5281/zenodo.25144641), which proves undecidability of unconditional linear information inequalities and fixed-field linear rank inequalities via two-counter machines.  No theorem or proof has changed.

\section{Preliminaries}\label{sec:prelim}

For subspaces $A,B$ of a vector space put $d(A,B)=\dim(A+B)-\dim(A\cap B)=\dim A/(A\cap B)+\dim B/(A\cap B)$.

\begin{lemma}\label{lem:dist}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $|\dim A-\dim B|\le d(A,B)$, and $d$ is a metric.
\item $d(A\cap C,B\cap C)\le d(A,B)$ and $d(A+C,B+C)\le d(A,B)$.
\item If $t$ is a lattice term in which variable $x_i$ occurs $o_i$ times, then $d(t(X),t(X'))\le\sum_io_i\,d(X_i,X'_i)$, and so $|\dim t(X)-\dim t(X')|\le\sum_io_id(X_i,X_i')$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The first claim is clear.  For the triangle inequality, $A\cap C\supseteq(A\cap B)\cap(B\cap C)$ and $\dim((A\cap B)\cap(B\cap C))\ge\dim(A\cap B)+\dim(B\cap C)-\dim B$; so $d(A,C)=\dim A+\dim C-2\dim(A\cap C)\le d(A,B)+d(B,C)$.
(b) $(A\cap C)/(A\cap B\cap C)$ injects into $A/(A\cap B)$, and symmetrically; this gives the first claim.  For the second, $(A+C)\cap(B+C)\supseteq(A\cap B)+C$, so $d(A+C,B+C)\le\dim\frac{A+C}{(A\cap B)+C}+\dim\frac{B+C}{(A\cap B)+C}$, and $\frac{A+C}{(A\cap B)+C}$ is an image of $A/(A\cap B)$.
(c) Induction on $t$: for $t=t_1\circ t_2$ with $\circ\in\{+,\cap\}$, use the triangle inequality through $t_1(X')\circ t_2(X)$ and (b).
\end{proof}

\section{Counter machines and a rank gap}\label{sec:machine}

A \emph{two-counter machine} $\mathfrak M$ has finitely many states with a start state $s_0$ and a set of halting states.  Every non-halting state $s$ carries one instruction: either $\mathrm{inc}(i)$ with a successor $s'$, or $\mathrm{test}(i)$ with successors $s_z,s_p$ ($i\in\{1,2\}$ a register).  The run starts in $s_0$ with both registers $0$; $\mathrm{inc}(i)$ adds $1$ to register $i$; $\mathrm{test}(i)$ goes to $s_z$ if register $i$ is $0$ and otherwise decrements register $i$ and goes to $s_p$.  For two-counter machines started at a given state with given register values $(a,b)$, whether the run reaches a halting state is undecidable: this is Minsky's theorem \cite[\S11.5 and Theorem~14.1-1]{MinskyBook}, as stated in \cite[Theorem~6, p.~16:4]{Dudenhefner} (see also Minsky~\cite{Minsky}).
The instructions used there are of the two kinds above (a decrement instruction that falls through on $0$ is a $\mathrm{test}(i)$), with the finitely many indices outside the program that occur (as successors, or as the given state) as halting states.  Hence whether the run from $s_0$ with both registers $0$ reaches a halting state is also undecidable: put $a$ new states with instruction $\mathrm{inc}(1)$, followed by $b$ new states with instruction $\mathrm{inc}(2)$, in front of the given state, the last of them leading to it, and take the first of them as $s_0$ (the given state itself if $a=b=0$).  A \emph{transition} $e\colon s\to s'$ is one of $\mathrm{inc}(i)$ from $s$, the zero branch $\mathrm{zero}(i)$, or the positive branch $\mathrm{dec}(i)$.

\subsection{The equations}
Work with square matrices over a field $k$ of one size $N$.  The variables are: $D_i,P_i$ ($i=1,2$); $R_s$ for each state $s$ (halting or not); and for each transition $e\colon s\to s'$ and $b\in\{1,2\}$: $T_{eb},S_{eb},Z_{eb}$, and for each register $i$ changed by $e$ an auxiliary $B_{ebi}$; further $Z_0$ and $K$.  Put $\Sigma_e=I$ for $\mathrm{inc}(i)$, $\Sigma_e=P_i$ for $\mathrm{zero}(i)$, $\Sigma_e=I-P_i$ for $\mathrm{dec}(i)$, and $\Xi_e=\Sigma_eR_s$.  The equations $f=0$ are the following; they are noncommutative polynomials with integer coefficients in the variables (the expansion of $\Xi_e=\Sigma_eR_s$ may repeat a word).
\begin{align}
&T_{eb}\Xi_e-R_{s'}Z_{eb},\qquad S_{eb}T_{ec}\Xi_e-\delta_{bc}\Xi_e\quad(b,c\in\{1,2\});\label{eq:E12}\\
&\text{for each register $i$, with $T=T_{eb}$, $D=D_i$, $P=P_i$, $B=B_{ebi}$:}\notag\\
&\qquad\text{$e$ increments $i$:}\quad DT-B,\ DB-BD,\ PB-BP,\ PT;\notag\\
&\qquad\text{$e$ decrements $i$:}\quad DT-TD,\ T-BD,\ PT-BPD;\notag\\
&\qquad\text{otherwise:}\quad DT-TD,\ PT-TP;\label{eq:E3}\\
&K-R_{s_0}Z_0,\qquad P_iK-K\quad(i=1,2).\label{eq:E4}
\end{align}
Let $\mathcal F$ be this finite list of polynomials; it is computed from $\mathfrak M$.

\begin{lemma}\label{lem:gap}
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $\mathfrak M$ halts, then over every field $k$ there are square matrices of some size with $f=0$ for all $f\in\mathcal F$ and $K\ne0$; the matrices have entries $0,1$.
\item If $\mathfrak M$ does not halt, then over every field $k$, for all square matrices of any size,
\begin{equation}\label{eq:gap}
\rank K\le5\sum_{f\in\mathcal F}\rank f.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Signals.}  For a vector $v$ and register $i$ say $v$ has \emph{signal} $n$ at $i$ if $P_iD_i^jv=0$ for $0\le j<n$ and $P_iD_i^nv=D_i^nv$.  Let $\mathrm{Sig}(n_1,n_2)$ be the subspace of vectors with signal $n_i$ at $i$ for both $i$ (a linear condition).  Note that a vector with signal $n$ at $i$ satisfies $P_iv=v$ if $n=0$ and $P_iv=0$ if $n\ge1$.

(i) Let the run be $s_0,s_1,\dots,s_{t_h}$ with counters $n(t)=(n_1(t),n_2(t))$ and transitions $e_t\colon s_t\to s_{t+1}$ ($t<t_h$), $s_{t_h}$ halting.  Let $\nu$ run over binary words of length $t=|\nu|\le t_h$.  Put $\Gamma_\nu$ with basis $\epsilon^\nu_{j_1j_2}$, $0\le j_i\le n_i(|\nu|)$, and $U=\bigoplus_\nu\Gamma_\nu$.  On each $\Gamma_\nu$ let $D_i$ lower $j_i$ by one (zero if $j_i=0$) and $P_i$ be the projection onto $j_i=0$.  Let $R_s$ be the sum, over $\nu$ with $s_{|\nu|}=s$, of the projections onto the top vectors $\epsilon^\nu_{n_1n_2}$ (coordinate projections of rank $1$; this defines $R_s$ for every state, including halting ones); $K$ the projection onto the top vector of the root and $Z_0=K$.  For a transition $e$ let $\mathcal N_e=\{\nu:|\nu|<t_h,\ e_{|\nu|}=e\}$.  For $\nu\in\mathcal N_e$ and $b=1,2$ let $\tau_{\nu b}\colon\Gamma_\nu\to\Gamma_{\nu b}$ shift the index $j_i$ up by one if $e=\mathrm{inc}(i)$; down by one, killing $j_i=0$, if $e=\mathrm{dec}(i)$; and be the identity on indices if $e=\mathrm{zero}(i)$.  Let $T_{eb}=\sum_{\nu\in\mathcal N_e}\tau_{\nu b}$ (zero on other summands), $Z_{eb}=T_{eb}\Xi_e$, and $S_{eb}$ the sum over $\nu\in\mathcal N_e$ of the maps sending the top vector of $\Gamma_{\nu b}$ to the top vector of $\Gamma_\nu$ (zero elsewhere).  For $e=\mathrm{inc}(i)$ let $B_{ebi}$ be the sum over $\nu\in\mathcal N_e$ of the inclusions $\Gamma_\nu\subset\Gamma_{\nu b}$ (zero on other summands); for $e=\mathrm{dec}(i)$ let it be the sum over $\nu\in\mathcal N_e$ of the maps $\Gamma_\nu\to\Gamma_{\nu b}$ sending $\epsilon^\nu_j\mapsto\epsilon^{\nu b}_j$ if $j_i\le n_i(|\nu|)-1$ and $\epsilon^\nu_j\mapsto0$ if $j_i=n_i(|\nu|)$ (zero on other summands).

Direct verification: at a node $\nu$ whose state is $s$, the top vector is fixed by $\Sigma_e$ exactly when $e$ is the transition taken at $\nu$ (for $\mathrm{zero}(i)$ the top has $j_i=0$ iff $n_i=0$, and otherwise $P_i$ kills it; for $\mathrm{dec}(i)$ the reverse).  Hence $\Xi_e$ is the sum of projections onto tops of nodes of $\mathcal N_e$, $T_{eb}\Xi_e$ sends them to the tops of the children (a shift maps top to top), and these lie in the image of $R_{s'}$ ($s'$ possibly halting); this gives \eqref{eq:E12}, and $S_{eb}T_{ec}\Xi_e=\delta_{bc}\Xi_e$ because the two children are different summands.  For \eqref{eq:E3}: if register $i$ is unchanged, $T$ is the identity on the $i$th index, so commutes with $D_i,P_i$.  If $e=\mathrm{inc}(i)$: $T\epsilon_j=\epsilon_{j+1}$ in the $i$th index, so $DT\epsilon_j=\epsilon_j=B\epsilon_j$, $PT\epsilon_j=0$, and $B$ commutes with $D$ and $P$.  If $e=\mathrm{dec}(i)$: $T\epsilon_j=\epsilon_{j-1}$ for $j_i\ge1$; $DT=TD$ by direct computation; $BD\epsilon_j=B\epsilon_{j-1}=\epsilon_{j-1}$ (for $j_i\ge1$; $0$ for $j_i=0$) is $T\epsilon_j$; $PT\epsilon_j=BPD\epsilon_j$, both being $\epsilon_0$ for $j_i=1$ and $0$ otherwise.  Finally $K=R_{s_0}Z_0$ and $P_iK=K$ since the root grid is one-dimensional.  Everything has entries in $\{0,1\}$ and holds over $\Z$, hence over every field.  $K\ne0$.

(ii) Let the run be infinite, with $s_t,n(t),e_t$ as before; $n_i(t)\le t$.  Put $\varepsilon=\sum_{f\in\mathcal F}\rank f$.  We construct subspaces $W_t\le\operatorname{im}R_{s_t}\cap\mathrm{Sig}(n(t))$ with
\[
\dim W_0\ge\rank K-\varepsilon,\qquad\dim W_{t+1}\ge2\bigl(\dim W_t-(t+1)\varepsilon\bigr).
\]
\emph{Start.}  Let $X_0=\{x:(K-R_{s_0}Z_0)x=0,\ (P_iK-K)x=0\ (i=1,2)\}$, of codimension at most $\varepsilon$, and $W_0=K(X_0)$; $\dim W_0\ge\rank K-\varepsilon$.  For $v=Kx$ we have $v=R_{s_0}Z_0x\in\operatorname{im}R_{s_0}$ and $P_iv=v$, i.e.\ $v\in\mathrm{Sig}(0,0)$.

\emph{Step.}  Let $W_t$ be given, $s=s_t$, $e=e_t$, $n=n(t)$; let $\widetilde W\le k^N$ be a subspace mapped isomorphically onto $W_t$ by $R_s$ (a lift).  For $x\in\widetilde W$ and $v=R_sx$ we have $\Sigma_ev=v$ because the signal of $v$ matches the branch actually taken, so $\Xi_ex=v$.  Let $X'\le\widetilde W$ be the set of $x$ for which the following polynomials vanish: the errors \eqref{eq:E12} of $e$ evaluated at $x$ (for both $b$ and $c$), and each error of \eqref{eq:E3} of $e$ (for $b=1,2$ and both registers) evaluated on the vectors $D_i^jv$ for $0\le j\le t$, where $v=R_sx$.  Imposing $f=0$ on a vector costs at most $\rank f$ in codimension, and each polynomial of $\mathcal F$ is imposed at most $t+1$ times, so $\operatorname{codim}_{\widetilde W}X'\le(t+1)\varepsilon$.  Let $W'=R_s(X')$ and $W_{t+1}=T_{e1}W'+T_{e2}W'$.  For $v\in W'$: $T_{eb}v=T_{eb}\Xi_ex=R_{s'}Z_{eb}x\in\operatorname{im}R_{s'}$, and $S_{eb}T_{ec}v=\delta_{bc}v$, so $T_{e1}v_1+T_{e2}v_2=0$ forces $v_1=v_2=0$ (apply $S_{e1}$, $S_{e2}$); hence $\dim W_{t+1}=2\dim W'$.  It remains to check $W_{t+1}\le\mathrm{Sig}(n(t+1))$.  Let $i$ be a register and $v\in W'$ with signal $m=n_i(t)\le t$ at $i$, $T=T_{eb}$.  If $e$ increments $i$: $D^jTv=BD^{j-1}v$ for $j\ge1$ (using $DT=B$ at $v$ and $DB=BD$ at $D^lv$, $l<j-1$), so $PD^jTv=BPD^{j-1}v$, which is $0$ for $1\le j\le m$ and equals $BD^mv=D^{m+1}Tv$ for $j=m+1$; and $PTv=0$.  So $Tv$ has signal $m+1$.  If $e$ decrements $i$ (then $m\ge1$): $D^jTv=TD^jv=BD^{j+1}v$ for $j\le m-1$ and $PD^jTv=PTD^jv=BPD^{j+1}v$; this vanishes for $j<m-1$ and equals $BD^mv=D^{m-1}Tv$ for $j=m-1$; so signal $m-1$.  If $i$ is unchanged, $D^jTv=TD^jv$ and $PD^jTv=TPD^jv$ give signal $m$.  All identities used were imposed on $D^jv$ with $j\le m\le t$.  (If $\dim W_t-(t+1)\varepsilon<0$ put $W_{t+1}=0$.)

\emph{Conclusion.}  Dividing by $2^{t+1}$: $\dim W_{t+1}/2^{t+1}\ge\dim W_t/2^t-(t+1)\varepsilon/2^t$.  Hence
$\dim W_t/2^t\ge\rank K-\varepsilon-\varepsilon\sum_{j\ge0}(j+1)2^{-j}=\rank K-5\varepsilon$.  Since $\dim W_t\le N$, the left side tends to $0$, proving \eqref{eq:gap}.
\end{proof}

\section{Frames, compilation, and the proof of Theorem~\ref{thm:five}}\label{sec:frame}

\subsection{Frames}
A \emph{list} is a tuple $\ell=(A_1,\dots,A_n;\mathcal D_1,\dots,\mathcal D_{n-1};\Pi)$ of subspaces of a vector space $V$.  Put $\hA_i=A_i+A_{i+1}$, $W=\sum_iA_i$, $W'=\sum_{i\ge2}A_i$.  Its \emph{penalty} is $e(\ell)=e_0+\sum_{i<n}e_i+e_\Pi$ with
\begin{align*}
e_0&=\textstyle\sum_i\dim A_i-\dim W,\\
e_i&=\dim(\mathcal D_i+\hA_i)-\dim\hA_i+\dim(\mathcal D_i\cap A_i)+\dim(\mathcal D_i\cap A_{i+1})\\
&\qquad+\sum_{j\in\{i,i+1\}}\bigl(\dim\hA_i-\dim((\mathcal D_i+A_j)\cap\hA_i)\bigr),\\
e_\Pi&=\dim(\Pi+W)-\dim W+\dim(\Pi\cap W')+\dim W-\dim((\Pi+W')\cap W).
\end{align*}
Every summand is nonnegative.  $e(\ell)=0$ holds iff the $A_i$ form a direct sum of subspaces of a common dimension $u$, each $\mathcal D_i\le A_i\oplus A_{i+1}$ is the graph of an isomorphism (meeting $A_i$ and $A_{i+1}$ in $0$ and projecting onto both), and $\Pi\le W$ is the graph of a linear map $A_1\to W'$.  We call such a list an \emph{exact frame}.

In an exact frame choose isomorphisms $\theta_i\colon U\to A_i$ ($U=A_1$, $\theta_1=\mathrm{id}$) with $\mathcal D_i=\{\theta_iu-\theta_{i+1}u\}$ (writing elements of $A_i\oplus A_{i+1}$ as sums), and for a linear $f\colon U\to U$ and $i\ne j$ put $\gr_{ij}(f)=\{\theta_iu-\theta_jfu:u\in U\}\le A_i\oplus A_j$.  Then $\gr_{ij}(0)=A_i$ and $\mathcal D_i=\gr_{i,i+1}(\id)$.

\begin{lemma}\label{lem:calculus}
In an exact frame, for distinct $i,j,k$ and linear maps $f,g$ of $U$:
\begin{align}
\gr_{ik}(gf)&=(\gr_{ij}(f)+\gr_{jk}(g))\cap(A_i+A_k),\label{eq:comp}\\
\gr_{ij}(f+g)&=\Bigl(\bigl[(\gr_{ij}(f)+A_k)\cap(\gr_{ik}(g)+A_j)\bigr]+\gr_{jk}(\id)\Bigr)\cap(A_i+A_j),\label{eq:add}\\
\dim A_i-\dim\bigl(\gr_{ij}(f)\cap\gr_{ij}(g)\bigr)&=\rank(f-g).\label{eq:rank6}
\end{align}
Moreover $\gr_{ij}(\id)=\gr_{ji}(\id)$ for all $i\ne j$; and if $\Pi=\{\theta_1u-\sum_{a=2}^{n}\theta_ax_au\}$ then $\gr_{1a}(x_a)=(\Pi+\sum_{c\ne1,a}A_c)\cap(A_1+A_a)$.
\end{lemma}

\begin{proof}
All computations use that the $A_c$ are independent, so components can be compared.  \eqref{eq:comp}: an element of $\gr_{ij}(f)+\gr_{jk}(g)$ is $\theta_iu-\theta_jfu+\theta_jw-\theta_kgw$; it lies in $A_i+A_k$ iff its $A_j$-component $\theta_j(w-fu)$ vanishes, i.e.\ $w=fu$, giving $\theta_iu-\theta_kgfu$.  \eqref{eq:add}: an element of $\gr_{ij}(f)+A_k$ has the form $\theta_iu-\theta_jfu+a_k$ and one of $\gr_{ik}(g)+A_j$ the form $\theta_iu'+a_j-\theta_kgu'$; equating $A_i$-components gives $u=u'$, so the intersection is $\{\theta_iu-\theta_jfu-\theta_kgu\}$.  Adding $\gr_{jk}(\id)=\{\theta_jw-\theta_kw\}$, the $A_k$-component is $-\theta_k(gu+w)$, which vanishes iff $w=-gu$, giving $\theta_iu-\theta_j(f+g)u$.  \eqref{eq:rank6}: $\gr_{ij}(f)\cap\gr_{ij}(g)=\{\theta_iu-\theta_jfu:fu=gu\}$ has dimension $\dim U-\rank(f-g)$.  Next $\gr_{ij}(\id)=\{\theta_iu-\theta_ju\}=\{\theta_ju'-\theta_iu'\}$ (put $u'=-u$).  Finally, an element of $\Pi+\sum_{c\ne1,a}A_c$ lies in $A_1+A_a$ iff its components outside $A_1,A_a$ vanish, leaving $\theta_1u-\theta_ax_au$.
\end{proof}

\emph{Term construction.}  Assume the exact frame has $n\ge q+4$ axes, the matrices $x_a$ being stored on the axes $a=2,\dots,q+1$, and the axes $q+2,\dots,n$ spare.  We build, for every $f\in\mathcal F$ (and for $K$), a lattice term in the items of the list whose dimension combination equals $\rank f$ in every exact frame.  A word $w=x_{a_1}\cdots x_{a_L}$ denotes the composition in which the last letter is applied last, so that $x_aw$ means $w$ first and then $x_a$, matching $\gr_{1a}(x_aw)$ below.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \emph{Differences.} $\gr_{ik}(\id)$ for $k>i+1$ is obtained from $\gr_{i,i+1}(\id)=\mathcal D_i$ by \eqref{eq:comp} with $f=g=\id$, $j=k-1$, inductively; and $\gr_{1a}(x_a)$ is given by Lemma~\ref{lem:calculus}.
\item \emph{Moves.} For distinct $i,j,k$ and any $f$, \eqref{eq:comp} with one of the maps equal to $\id$ gives $\gr_{ik}(f)=(\gr_{ij}(f)+\gr_{jk}(\id))\cap(A_i+A_k)$ and $\gr_{kj}(f)=(\gr_{ki}(\id)+\gr_{ij}(f))\cap(A_k+A_j)$.  So a graph can be moved to a new range or domain axis through a third axis.
\item \emph{Words.} Let $w$ be a word in $x_2,\dots,x_{q+1}$ and suppose a term for $\gr_{1c}(w)$ is known ($c\ne1$; for the empty word $c=2$ and $\gr_{12}(\id)=\mathcal D_1$).  For the next letter $x_a$: if $c=a$, first move $\gr_{1c}(w)$ to $\gr_{1c'}(w)$ with $c'$ a spare axis.  Then $\gr_{ca}(x_a)=(\gr_{c1}(\id)+\gr_{1a}(x_a))\cap(A_c+A_a)$ is \eqref{eq:comp} with $(i,j,k)=(c,1,a)$, and $\gr_{1a}(x_aw)=(\gr_{1c}(w)+\gr_{ca}(x_a))\cap(A_1+A_a)$ is \eqref{eq:comp} with $(1,c,a)$.  A word of length $L$ gets a term of size $O(L)$, with a constant depending on $n$.
\item \emph{Sums and rank.} For a polynomial $g^\pm$ with positive coefficients, move each word to $\gr_{12}$ and add them by \eqref{eq:add} with $(i,j,k)=(1,2,3)$, moving the next word to $\gr_{13}$ through a third axis (available as $n\ge4$); the result is again at $\gr_{12}$, and the empty sum is $\gr_{12}(0)=A_1$.  Writing $f=g^+-g^-$, \eqref{eq:rank6} gives $\rank f=\dim A_1-\dim(\gr_{12}(g^+)\cap\gr_{12}(g^-))$.
\end{enumerate}
Let $F(\ell)$ be the term-expression for $\rank K$ minus $5$ times the sum of the term-expressions for $\rank f$, $f\in\mathcal F$.  Then $F(\ell)$ is an explicit integer combination of dimensions of lattice terms in the items of $\ell$, and for every exact frame
\begin{equation}\label{eq:Fexact}
F(\ell)=\rank K-5\sum_{f\in\mathcal F}\rank f,
\end{equation}
where the matrices $x_a\colon U\to U$ are read from $\Pi$.

\subsection{Correction of an approximate frame}

For lists $\ell,\ell'$ on the same axes put $\delta(\ell,\ell')=\sum_{\text{items}}d(\text{item},\text{item}')$.

\begin{lemma}\label{lem:correct}
For every list $\ell$ with $n\ge1$ axes in $V$ there is an exact frame $\bar\ell$ in $V$ with $\delta(\ell,\bar\ell)\le14457\,n\,e(\ell)$.
\end{lemma}

\begin{proof}
\emph{Lipschitz constant.}  $e(\ell)$ is a signed sum of dimensions of lattice terms; counting the occurrences of each item gives: in $e_0$ each $A_i$ occurs twice; in $e_i$ the item $\mathcal D_i$ occurs $5$ times, and each of $A_i,A_{i+1}$ occurs $8$ times; in $e_\Pi$, $\Pi$ occurs $3$ times, $A_1$ four times and $A_j$ ($j\ge2$) six times.  Hence each $A_j$ occurs at most $2+8+8+6=24$ times in total, $\mathcal D_i$ $5$ times and $\Pi$ $3$ times.  By Lemma~\ref{lem:dist}(c),
\begin{equation}\label{eq:lipe}
|e(\ell)-e(\ell')|\le24\,\delta(\ell,\ell').
\end{equation}
\emph{Stage 1: directness.}  Let $A_i^1\le A_i$ be a complement of $A_i\cap(A_1+\dots+A_{i-1})$ in $A_i$.  The $A_i^1$ are independent, $\sum A^1_i=W$, and $\sum_id(A_i,A_i^1)=\sum_i(\dim A_i-\dim A_i^1)=e_0$.  Put $\hA^1_i=A_i^1\oplus A_{i+1}^1$, $\mathcal D_i^1=\mathcal D_i\cap\hA^1_i$ and $\Pi^1=\Pi\cap W$.  Since $\mathcal D_i^1\le\mathcal D_i$ and $\hA^1_i\le\hA_i$, $d(\mathcal D_i,\mathcal D_i^1)=\dim(\mathcal D_i+\hA^1_i)-\dim\hA^1_i\le(\dim(\mathcal D_i+\hA_i)-\dim\hA_i)+(\dim\hA_i-\dim\hA_i^1)$, and $\dim\hA_i-\dim\hA^1_i\le(\dim A_i-\dim A^1_i)+(\dim A_{i+1}-\dim A^1_{i+1})$; summed over the edges the last terms give at most $2e_0$.  Also $d(\Pi,\Pi^1)=\dim(\Pi+W)-\dim W$.  So $\delta(\ell,\ell^1)\le3e(\ell)$, and by \eqref{eq:lipe} $e(\ell^1)\le(1+3\cdot24)e(\ell)=73e(\ell)=:e_1$.

\emph{Stage 2: equal dimensions.}  In $\ell^1$ the axes are independent, $\mathcal D_i^1\le\hA_i^1$ and $\Pi^1\le W$.  Put $a_i=\dim A_i^1$.  For an edge $\mathcal D=\mathcal D_i^1$ let $\mu_i=\dim\mathcal D\cap A_i^1$, $\mu_{i+1}=\dim\mathcal D\cap A^1_{i+1}$, and let $\sigma_i=\dim\hA^1_i-\dim(\mathcal D+A^1_i)$, $\sigma_{i+1}=\dim\hA^1_i-\dim(\mathcal D+A^1_{i+1})$ be the two deficiencies (the summands of $e_i$ of the last type).  Since $\dim(\mathcal D+A_i^1)=\dim\mathcal D+a_i-\mu_i$, we get $\sigma_i=a_{i+1}-\dim\mathcal D+\mu_i$ and $\sigma_{i+1}=a_i-\dim\mathcal D+\mu_{i+1}$; thus
\[
\dim\mathcal D=a_{i+1}-\sigma_i+\mu_i=a_i-\sigma_{i+1}+\mu_{i+1},\qquad |a_i-a_{i+1}|\le e_i(\ell^1).
\]
Let $u=\min a_i$; along the path every $a_i-u\le e(\ell^1)$.  Choose $A_i^2\le A_i^1$ of dimension $u$; then $\sum_id(A_i^1,A_i^2)\le n\,e_1$.  Put $\mathcal D_i^2=\mathcal D_i^1\cap(A_i^2\oplus A_{i+1}^2)$ and $\Pi^2=\Pi^1\cap\sum A_i^2$.  As $\mathcal D^1_i\le\hA^1_i$, $d(\mathcal D^1_i,\mathcal D^2_i)\le\dim\hA^1_i-\dim\hA^2_i=(a_i-u)+(a_{i+1}-u)$, which sums over the edges to at most $2n\,e_1$; and $d(\Pi^1,\Pi^2)\le\dim W-\dim\sum A^2_i\le n\,e_1$.  So $\delta(\ell^1,\ell^2)\le4n\,e_1$ and $e(\ell^2)\le(1+4\cdot24\,n)e_1=(1+96n)e_1=:e_2$.

\emph{Stage 3: isomorphisms.}  In $\ell^2$ all axes have dimension $u$.  For an edge $\mathcal D=\mathcal D^2_i$ with kernels $N_i=\mathcal D\cap A_i^2$, $N_{i+1}=\mathcal D\cap A_{i+1}^2$ (dimensions $\mu_i,\mu_{i+1}$) and deficiencies $\sigma_i,\sigma_{i+1}$ as above, let $\mathcal D_0$ be a complement of $N_i\oplus N_{i+1}$ in $\mathcal D$.  It projects injectively to both axes, so it is the graph of an isomorphism $\varphi$ between subspaces of dimension $r=\dim\mathcal D-\mu_i-\mu_{i+1}$.  Extend $\varphi$ to an isomorphism $\bar\varphi\colon A_i^2\to A^2_{i+1}$ (complements have equal dimension) and put $\bar{\mathcal D}_i=\{a-\bar\varphi a\}\supseteq\mathcal D_0$.  Then $d(\mathcal D,\bar{\mathcal D}_i)\le\dim\mathcal D+u-2r=(u-r)+\mu_i+\mu_{i+1}$, and $u-r=\sigma_i+\mu_{i+1}$ because $\dim\mathcal D=u-\sigma_i+\mu_i$; so $d(\mathcal D,\bar{\mathcal D}_i)\le\sigma_i+\mu_i+2\mu_{i+1}\le2e_i(\ell^2)$.  Likewise let $\sigma_\Pi=\dim W-\dim((\Pi^2+W')\cap W)=u-\dim\pi_1(\Pi^2)$ and $\mu_\Pi=\dim(\Pi^2\cap W')$, where $\pi_1$ is the projection to $A_1^2$ along $W'$; a complement of $\Pi^2\cap W'$ in $\Pi^2$ is the graph of a map $\pi_1(\Pi^2)\to W'$, which we extend to a map $A_1^2\to W'$ whose graph is $\bar\Pi$; then $d(\Pi^2,\bar\Pi)\le\sigma_\Pi+\mu_\Pi\le e_\Pi(\ell^2)$.  Thus $\delta(\ell^2,\bar\ell)\le2e(\ell^2)=2e_2$, and $\bar\ell$ is an exact frame in $V$.

Altogether, with $e_1=73e$, $e_2=(1+96n)\cdot73e\le97n\cdot73e$, for $n\ge1$,
\[
\delta(\ell,\bar\ell)\le3e+4n\cdot73e+2\cdot97n\cdot73e\le(3+292+14162)\,n\,e=14457\,n\,e .\qedhere
\]
\end{proof}

\subsection{The construction and proof of Theorem~\ref{thm:five}}
Let $\mathcal F,K$ be as in Lemma~\ref{lem:gap} with $q$ matrix variables to be placed on axes; take $l$ with $2l+1\ge q+4$ and $n=2l+1$.  Given five subspaces $X,Y,H_g,H_h,\Pi$ of a space $V$ we define a list $\ell(X,Y,H_g,H_h,\Pi)$ by explicit lattice terms.  In the \emph{standard configuration}, let $U$ be a space and $X=U_0\oplus\dots\oplus U_l$, $Y=Y_1\oplus\dots\oplus Y_l$ with all summands copies of $U$ and $V=X\oplus Y$; let $H_g=\{y-g(y)\}$, $H_h=\{y-h(y)\}$ where $g,h\colon Y\to X$ map $Y_i$ identically onto $U_{i-1}$, respectively $U_i$.  For a map $\varphi\in\{g,h\}$, $Z\le X$ and $Z'\le Y$ put $\mathrm{back}_\varphi(Z)=(H_\varphi+Z)\cap Y$ and $\mathrm{fwd}_\varphi(Z')=(H_\varphi+Z')\cap X$.  An element of $H_\varphi+Z$ has the form $y-\varphi(y)+z$ with $y\in Y$, $z\in Z$, and lies in $Y$ iff $z=\varphi(y)$; hence $\mathrm{back}_\varphi(Z)=\varphi^{-1}(Z)$.  An element of $H_\varphi+Z'$ has the form $y-\varphi(y)+y'$ with $y'\in Z'$ and lies in $X$ iff $y'=-y$, so $y\in Z'$ and the element is $-\varphi(y)$; hence $\mathrm{fwd}_\varphi(Z')=\varphi(Z')$.  Both $g$ and $h$ are injective, with $g(Y_i)=U_{i-1}$ and $h(Y_i)=U_i$.  Define the terms $S_0=X$, $S_{j+1}=\mathrm{fwd}_h(\mathrm{back}_g(S_j))$ and $P_l=X$, $P_{j-1}=\mathrm{fwd}_g(\mathrm{back}_h(P_j))$.  Then $S_j=U_j+\dots+U_l$ (since $g^{-1}(U_j+\dots+U_l)=Y_{j+1}+\dots+Y_l$ and $h$ of it is $U_{j+1}+\dots+U_l$) and $P_j=U_0+\dots+U_j$ (since $h^{-1}(U_0+\dots+U_j)=Y_1+\dots+Y_j$ and $g$ of it is $U_0+\dots+U_{j-1}$).  Put $U_j=S_j\cap P_j$ (as a term) and $Y_i=\mathrm{back}_g(U_{i-1})=g^{-1}(U_{i-1})$.  The edges are $H_g\cap(U_{i-1}+Y_i)$ and $H_h\cap(Y_i+U_i)$.  Order the axes $U_0,Y_1,U_1,\dots,Y_l,U_l$ along the path of edges.  For $\Pi$ take $\{u-\sum_ax_au\}$ with $u\in U_0$ and $x_au$ placed in the $a$th axis, $a=2,\dots,q+1$.  For arbitrary five subspaces, $\ell(X,Y,H_g,H_h,\Pi)$ is the list given by the same lattice terms; they are computable from $l$.

$F(\ell)$ is a combination of dimensions of lattice terms in the items of $\ell$, so by Lemma~\ref{lem:dist}(c) $|F(\ell)-F(\ell')|\le L_F\,\delta(\ell,\ell')$ for an integer $L_F$ computed from the terms.  Put $\lambda=14457\,L_Fn$ and
\[
\Psi=\lambda\,e(\ell)-F(\ell),
\]
an integer combination of dimensions of lattice terms in $X,Y,H_g,H_h,\Pi$.

\begin{proof}[Proof of Theorem~\ref{thm:five}]
\emph{$\mathfrak M$ does not halt.}  Let $(X,Y,H_g,H_h,\Pi)$ be arbitrary subspaces of $V$ over a field $k$ and $\ell=\ell(X,Y,H_g,H_h,\Pi)$.  By Lemma~\ref{lem:correct} there is an exact frame $\bar\ell$ with $\delta(\ell,\bar\ell)\le14457\,n\,e(\ell)$.  By \eqref{eq:Fexact} and Lemma~\ref{lem:gap}(ii), $F(\bar\ell)\le0$.  Hence $F(\ell)\le F(\bar\ell)+L_F\delta(\ell,\bar\ell)\le\lambda e(\ell)$, i.e.\ $\Psi\ge0$.

\emph{$\mathfrak M$ halts.}  Take the matrices of Lemma~\ref{lem:gap}(i), $U=k^N$, and the standard configuration.  Then $\ell$ is an exact frame ($e=0$) and $F=\rank K\ge1$ by \eqref{eq:Fexact}, so $\Psi\le-1$.

Thus \eqref{eq:dim} with the terms of $\Psi$ is valid over every field iff $\mathfrak M$ does not halt, and invalid over every field iff it halts.  The map $\mathfrak M\mapsto(t_j,b_j)$ is computable and involves no field.  A procedure deciding $\mathrm{DIM}_k(5)$, for any one field $k$ (computable or not), would therefore decide halting: $\mathfrak M$ halts iff the instance is invalid over $k$.  The same holds for $\mathrm{DIM}_{\mathrm{all}}(5)$, since an instance is valid over all fields iff $\mathfrak M$ does not halt.
\end{proof}

\begin{remark}\label{rem:chen}
The undecidability statements of Theorems~\ref{thm:five} and~\ref{thm:padic} also follow from Chen's Corollary~7~\cite{Chen1}, as stated, by a substitution that uses only the standard configuration of Section~4.3, together, for Theorem~\ref{thm:padic}, with the translation of Section~\ref{sec:padic} and Lemma~\ref{lem:incidence}; Lemmas~\ref{lem:gap} and~\ref{lem:correct} are not used.  (The undecidability of $\mathrm{RANK}_k$ and $\mathrm{RANK}_{\mathrm{all}}$ used below is taken from Corollary~7, not from Theorem~\ref{thm:join}, which is deduced here from Theorem~\ref{thm:five}; so the remark rests on Chen's preprint and is not a second proof within the paper.)

Let $\sum_{\emptyset\ne S\subseteq[d]}c_S\dim\sum_{i\in S}Z_i\ge0$ be a linear rank inequality in $d\ge1$ variables; the term for $S=\emptyset$ vanishes and is dropped, and an inequality in no variables is read as one in a single variable with zero coefficient.  Take the least $l$ with $2l+1\ge d+1$, put $n=2l+1$, let $A_1,\dots,A_n$ be the lattice terms in $X,Y,H_g,H_h$ that define the axes $U_0,Y_1,U_1,\dots,Y_l,U_l$ above, in this order, and put
\[
\tau_a=\Bigl(\Pi+\sum_{c\in[n]\setminus\{1,a\}}A_c\Bigr)\cap A_1\quad(2\le a\le n),\qquad t_S=\sum_{i\in S}\tau_{i+1}\quad(\emptyset\ne S\subseteq[d]).
\]
These are lattice terms in $X,Y,H_g,H_h,\Pi$, computed from $d$, so the map from $(d,(c_S))$ to the instance $\sum_Sc_S\dim t_S\ge0$ of \eqref{eq:dim} is computable.

\emph{Validity.}  Let $X,Y,H_g,H_h,\Pi$ be arbitrary subspaces of a finite-dimensional $k$-space $V$, and let $Z_i\le V$ be the value of $\tau_{i+1}$.  Then $t_S$ takes the value $\sum_{i\in S}Z_i$, so $\sum_Sc_S\dim t_S$ is the left side of the rank inequality at $(Z_1,\dots,Z_d)$.  Hence if the rank inequality is valid over $k$, so is $\sum_Sc_S\dim t_S\ge0$.

\emph{Failure.}  Let $Z_1,\dots,Z_d$ be subspaces of a finite-dimensional $k$-space $U$ with $\sum_Sc_S\dim\sum_{i\in S}Z_i<0$.  Choose linear maps $x_{i+1}\colon U\to U$ with $\ker x_{i+1}=Z_i$ (a projection along $Z_i$ onto a complement), and put $x_a=0$ for $d+1<a\le n$.  Take the standard configuration on $U$ with this $l$, except that $\Pi=\{\theta_1u-\sum_{a=2}^n\theta_ax_au:u\in U\}$, where $\theta_1$ is the copy $U\to U_0$ and, for $a\ge2$, $\theta_a$ is an isomorphism of $U$ onto the $a$th axis (for instance the copy).  The terms $A_c$ do not involve $\Pi$, so by the computations above they take the values $U_0,Y_1,\dots,U_l$, which are independent.  An element $\theta_1u-\sum_{b\ge2}\theta_bx_bu+\sum_{c\ne1,a}w_c$ ($w_c\in A_c$) of $\Pi+\sum_{c\ne1,a}A_c$ lies in $A_1$ if and only if its components in the axes $A_b$, $b\ge2$, vanish, that is, $w_c=\theta_cx_cu$ for $c\ne1,a$ and $x_au=0$.  So $\tau_a$ takes the value $\theta_1(\ker x_a)$.  When every $\theta_a$ is the copy, this is the last identity of Lemma~\ref{lem:calculus} intersected with $A_1$, the configuration being an exact frame whose isomorphisms are the copies.  Hence $t_S$ takes the value $\theta_1\bigl(\sum_{i\in S}Z_i\bigr)$, of dimension $\dim\sum_{i\in S}Z_i$, and $\sum_Sc_S\dim t_S\ge0$ fails over $k$.

\emph{Consequences.}  For every field $k$ the map is therefore a many-one reduction of $\mathrm{RANK}_k$ to $\mathrm{DIM}_k(5)$.  It also reduces $\mathrm{RANK}_{\mathrm{all}}$ to $\mathrm{DIM}_{\mathrm{all}}(5)$: an inequality valid over every field goes to one valid over every field, and one that fails over a field $k$ goes to one that fails over $k$.  Corollary~7 states that validity of homogeneous integer linear rank inequalities is co-r.e.-complete over every fixed field and simultaneously over all fields; the input formats translate computably into those of $\mathrm{RANK}_k$ and $\mathrm{RANK}_{\mathrm{all}}$, and a co-r.e.-complete set is not decidable, so $\mathrm{RANK}_k$ and $\mathrm{RANK}_{\mathrm{all}}$ are undecidable, and hence so are $\mathrm{DIM}_k(5)$ for every field $k$ and $\mathrm{DIM}_{\mathrm{all}}(5)$.  The proof of Theorem~\ref{thm:padic} uses the data $t_j,b_j$ of Theorem~\ref{thm:five} only through two properties: validity over $\F_p$ if $\mathfrak M$ does not halt, and, if $\mathfrak M$ halts, a violating five-tuple of subspaces of a finite-dimensional $\F_p$-space with $H_h\cap\Pi=0$.  The instance $\sum_Sc_S\dim t_S\ge0$ has the first property if the rank inequality is valid over $\F_p$.  If it is not, the failure configuration above, over $k=\F_p$, has the second: an element of $H_h$ has zero $U_0$-component, while a nonzero element of $\Pi$ has nonzero $U_0$-component $\theta_1u$, because for $a\ge2$ the $a$th axis is one of $Y_1,U_1,\dots,Y_l,U_l$, which together with $U_0$ form a direct sum.  So the translation in that proof, with Lemma~\ref{lem:incidence}, maps a linear rank inequality to an instance of the problem of Theorem~\ref{thm:padic} that is valid if and only if the rank inequality is valid over $\F_p$, and Corollary~7 over $\F_p$ gives the undecidability asserted in Theorem~\ref{thm:padic}.  The first assertion of Theorem~\ref{thm:five}, a single computable map whose instances are valid over every field if $\mathfrak M$ does not halt and fail over every field if $\mathfrak M$ halts, is not part of the statement of Corollary~7.
\end{remark}

\section{Eliminating intersections: the proof of Theorem~\ref{thm:join}}\label{sec:meet}

Let $t_1,\dots,t_r$ be lattice terms in $X_1,\dots,X_m$ and $b_j\in\Z$.  Let $\mathcal N$ be the set of $\cap$-nodes in the syntax trees of the $t_j$.  Introduce a new variable $O_\nu$ for each $\nu\in\mathcal N$.  For a term $\tau$ define $\tau'$ recursively: variables map to themselves; $(\tau_1+\tau_2)'=\tau_1'+\tau_2'$; and if $\nu$ is the root node of $\tau=\tau_1\cap\tau_2$, then $\tau'=O_\nu$.  Every $\tau'$ is a sum of variables.  For $\nu=\tau_1\cap\tau_2$ put $A_\nu=\tau_1'$, $A'_\nu=\tau_2'$ and
\[
\mathrm{pen}_\nu=\dim A_\nu+\dim A'_\nu-\dim(A_\nu+A'_\nu)-\dim O_\nu+2\bigl(\dim(O_\nu+A_\nu)-\dim A_\nu+\dim(O_\nu+A'_\nu)-\dim A'_\nu\bigr).
\]
Each dimension here is that of a sum of a subset of the variables $X_i,O_\nu$.  Let $\beta=\sum_j|b_j|$ and
\[
\Omega=\sum_jb_j\dim t_j'+\beta\sum_{\nu\in\mathcal N}\mathrm{pen}_\nu,
\]
a combination of dimensions of sums of subsets of $m+|\mathcal N|$ variables.

\begin{lemma}\label{lem:pen}
For subspaces $O,A,A'$: $\mathrm{pen}\ge d(O,A\cap A')\ge0$, with $\mathrm{pen}=0$ if $O=A\cap A'$.
\end{lemma}

\begin{proof}
Put $I=A\cap A'$, $c_A=\dim(O+A)-\dim A=\dim O-\dim(O\cap A)$ and similarly $c_{A'}$.  Then $\mathrm{pen}=\dim I-\dim O+2(c_A+c_{A'})$.  Since $O\cap I=(O\cap A)\cap(O\cap A')$, $\dim O-\dim(O\cap I)\le c_A+c_{A'}$, so $d(O,I)=\dim I-\dim O+2(\dim O-\dim(O\cap I))\le\mathrm{pen}$.  If $O=I$ then $c_A=c_{A'}=0$ and $\mathrm{pen}=\dim I-\dim I=0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:join}]
\emph{Claim:} $\sum_jb_j\dim t_j(X)\ge0$ for all $X$ over a field $k$ iff $\Omega\ge0$ for all $(X,O)$ over $k$.

($\Leftarrow$) Given $X$, define $O_\nu$ bottom-up as the true intersection of the true values of the two children.  By Lemma~\ref{lem:pen} all penalties vanish and $t_j'=t_j(X)$, so $\Omega=\sum b_j\dim t_j(X)$.

($\Rightarrow$) Let $X,O$ be arbitrary.  We show $d(\tau'(X,O),\tau(X))\le\sum_{\nu\in\mathcal N(\tau)}\mathrm{pen}_\nu$ for every subterm $\tau$ of the $t_j$ by induction.  Variables: $0$.  Joins: by Lemma~\ref{lem:dist}(a),(b) the errors of the two summands add.  For $\tau=\tau_1\cap\tau_2$ at node $\nu$:
\[
d(O_\nu,\tau_1(X)\cap\tau_2(X))\le d(O_\nu,\tau_1'\cap\tau_2')+d(\tau_1'\cap\tau_2',\tau_1\cap\tau_2)\le\mathrm{pen}_\nu+d(\tau_1',\tau_1)+d(\tau_2',\tau_2)
\]
by Lemma~\ref{lem:pen} and Lemma~\ref{lem:dist}(b).  Hence $|\dim t_j'-\dim t_j(X)|\le\sum_{\nu\in\mathcal N(t_j)}\mathrm{pen}_\nu$, and so $\sum_jb_j\dim t_j'\ge\sum_jb_j\dim t_j(X)-\beta\sum_\nu\mathrm{pen}_\nu$, i.e.\ $\Omega\ge\sum_jb_j\dim t_j(X)\ge0$ if the original inequality is valid.

Apply the claim to the terms of Theorem~\ref{thm:five}: $\Omega$ is a linear rank inequality in $n=5+|\mathcal N|$ variables, valid over $k$ iff the original inequality is; $\Omega$ and $n$ are computed from the machine by a map that involves no field.

\emph{Undecidability over every fixed field and simultaneously over all fields.}  By Theorem~\ref{thm:five}, if $\mathfrak M$ does not halt then the original inequality is valid over every field, hence by the claim (applied over each field separately) $\Omega\ge0$ over every field; if $\mathfrak M$ halts it fails over every field, hence $\Omega\ge0$ fails over every field.  A procedure deciding $\mathrm{RANK}_k$ for one field $k$ would decide whether $\mathfrak M$ halts ($\mathfrak M$ halts iff $\Omega\ge0$ is invalid over $k$).  A procedure deciding $\mathrm{RANK}_{\mathrm{all}}$ would decide it as well: $\Omega\ge0$ is valid over all fields iff $\mathfrak M$ does not halt, because in the halting case it fails over every field, in particular over some field, and in the non-halting case it holds over every field.  All steps are valid over an arbitrary field $k$, and the integers and terms are computed from $\mathfrak M$ alone; this is why the same computable map serves for every field and for all fields at once.
\end{proof}

\section{The \texorpdfstring{$p$}{p}-adic version}\label{sec:padic}

Let $R=\Z_p$.

\begin{lemma}\label{lem:incidence}
Let $m\ge2$ and $J_1,\dots,J_m\le\F_p^{N_0}$ with $J_{m-1}\cap J_m=0$.  Choose $M_i\in M_{N_0}(R)$ whose reductions mod $p$ have kernel $J_i$, and put
\[
\mathcal B=\bigoplus_{i=1}^m(R/p^{2i-1})^{N_0},\qquad\mathcal A=\operatorname{im}\bigl[\theta\colon x\mapsto(p^{i-1}M_ix)_{i=1}^m\bigr]\le\mathcal B.
\]
Then $\mathcal A/p\mathcal A\cong\F_p^{N_0}$ via $\theta(x)\mapsto x\bmod p$, and for each $i$
\[
J_i=\text{image in }\mathcal A/p\mathcal A\text{ of }\{a\in\mathcal A:p^{i-1}a\in p^{2i-1}\mathcal B\}.
\]
\end{lemma}

\begin{proof}
$\theta(x)=0$ iff $M_ix\in p^iR^{N_0}$ for all $i$.  The stacked matrix $\binom{M_{m-1}}{M_m}\colon R^{N_0}\to R^{2N_0}$ is injective mod $p$, so some $N_0\times N_0$ minor of it is nonzero mod $p$ and hence a unit of $R$ ($R$ is local); inverting the corresponding square block gives an integral left inverse, so $M_{m-1}x\in p^{m-1}R^{N_0}$ and $M_mx\in p^mR^{N_0}$ force $x\in p^{m-1}R^{N_0}\subseteq pR^{N_0}$.  So $\ker\theta\le pR^{N_0}$ and $\mathcal A/p\mathcal A=R^{N_0}/pR^{N_0}$.  For $a=\theta(x)$ the $j$th component of $p^{i-1}a$ is $p^{i+j-2}M_jx\in R/p^{2j-1}$.  Membership in $p^{2i-1}\mathcal B$ means: for $j<i$, $p^{i+j-2}M_jx=0$ in $R/p^{2j-1}$, automatic since $i+j-2\ge2j-1$; for $j>i$, $p^{i+j-2}M_jx\in p^{2i-1}$, automatic since $i+j-2\ge2i-1$; for $j=i$, $p^{2i-2}M_ix\in p^{2i-1}$, i.e.\ $M_ix\equiv0\bmod p$.  So the condition is $x\bmod p\in J_i$, and every element of $J_i$ lifts.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:padic}]
\emph{Translation.}  Let $t_j$, $b_j$ be the data of Theorem~\ref{thm:five} (five variables $X,Y,H_g,H_h,\Pi$), taken over $\F_p$.  For $i=1,\dots,5$ define the shift terms
\[
\tilde J_i=\bigl(a\cap(p^{2i-1}q:p^{i-1})\bigr)+pa,
\]
where $p^rq$ and $(\,\cdot:p^{s})$ denote $r$-fold application of $X\mapsto pX$ and $s$-fold application of $X\mapsto(X:p)$.  Let $\tau_j=t_j(\tilde J_1,\dots,\tilde J_5)$ (with $\tilde J_1,\dots,\tilde J_5$ substituted for $X,Y,H_g,H_h,\Pi$).  In a triple, all values of $\tau_j$ contain $p\alpha$, and the subgroups of $\alpha$ containing $p\alpha$ correspond to subspaces of the $\F_p$-space $\alpha/p\alpha$ compatibly with $+$ and $\cap$.  Hence, with $J_i=\tilde J_i/p\alpha\le\alpha/p\alpha$, $\len\tau_j=\dim t_j(J_1,\dots,J_5)+\len(p\alpha)$, and
\[
\sum_jb_j\dim t_j(J_1,\dots,J_5)=\sum_jb_j\len\tau_j-\Bigl(\sum_jb_j\Bigr)\len(pa).
\]
Here a shift term inside $\len$ stands for its value; the value of $pa$ is $p\alpha$.  The right side is an integer combination of lengths of shift terms.

\emph{Non-halting.}  If $\mathfrak M$ does not halt, the inequality \eqref{eq:dim} for $t_j,b_j$ is valid over $\F_p$ by Theorem~\ref{thm:five}, so the right side is $\ge0$ on every triple, whatever its exponent.

\emph{Halting.}  The exact witness over $\F_p$ of Theorem~\ref{thm:five} consists of five subspaces $X,Y,H_g,H_h,\Pi$ of an $N_0$-dimensional space which violate the inequality; $H_h\cap\Pi=0$ (an element of $H_h$ has zero $U_0$-component, while a nonzero element of $\Pi$ has nonzero $U_0$-component).  Let $J_1,\dots,J_5$ be these subspaces in this order, $M_i,\mathcal B,\mathcal A$ as in Lemma~\ref{lem:incidence} ($m=5$, exponent of $\mathcal B$ dividing $p^9$).  Choose free $R$-modules $F_1,F_2,F_3$ of finite rank with surjections $F_i\to\mathcal B,\mathcal B,\mathcal B/\mathcal A$, kernels $L_1,L_2,L_3$, and let $E\le F_1\oplus F_2\oplus F_3$ be the preimage of $\Gamma=\{(b,b,b\bmod\mathcal A):b\in\mathcal B\}$.  Then $L_i\le E$; $E\cap F_i=L_i$ because $\Gamma$ has no nonzero element supported on one factor, so $E/L_i$ embeds in the free module $(F_1\oplus F_2\oplus F_3)/F_i$ and is torsion-free; $E$ is free of finite rank, as a submodule of the free module $F_1\oplus F_2\oplus F_3$ of finite rank over the principal ideal domain $R$; $\Lambda=L_1\oplus L_2\oplus L_3$ has $E/\Lambda=\Gamma\cong\mathcal B$ and $p^9Q=0$.  Since $\bar L_1+\bar L_2=(F_1\oplus F_2)\otimes\Q_p$ and $\Gamma\cap(\mathcal B\oplus\mathcal B\oplus0)=\{(a,a,0):a\in\mathcal A\}$, the pair saturation has image $\alpha=\mathcal A$ in $Q\cong\mathcal B$.  By Lemma~\ref{lem:incidence}, $\alpha/p\alpha\cong\F_p^{N_0}$ and $\tilde J_i/p\alpha=J_i$.  So the right side equals $\sum_jb_j\dim t_j(J_1,\dots,J_5)<0$.

Thus the instance consisting of the $\tau_j,b_j$ together with the term $pa$ and coefficient $-\sum_jb_j$ is valid on all triples with $p^9Q=0$ iff $\mathfrak M$ does not halt.
\end{proof}

\section*{Declaration of generative AI assistance}

The author used Claude (Anthropic) and ChatGPT/Codex (OpenAI) as research and
software-assistance tools for exploratory mathematics, manuscript
organization, citation checking and language editing.  The author reviewed and
approved the final manuscript and accepts full responsibility for its
contents.

\end{document}